\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={One algebraic coordinate on a quartic},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries One algebraic coordinate on a quartic}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a decidable totally real multiquadratic field where one
parameter in a ternary quartic encodes halting over the field, its
integers and every intermediate ring.
Descent leaves just two affine points on a fixed elliptic curve,
and one prime obstructs both corresponding levels of a quadratic form.
We use the theorem of Frei and Tinkov\'a to choose shifts whose
differences divide a common constant, so any pair of primes supplied
by Maynard gives an integral point on the same equation.
A second quartic allows just one algebraic integer of degree at
most four alongside two ordinary integers.
Both constructions also give quaternary quartics, with smoothness,
geometric integrality and smooth integral points at every prime.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.

\tableofcontents
\section{Introduction}

Suppose we allow just one of three integer variables to range
over algebraic integers in a prescribed infinite field. Can
integral solubility already be undecidable if the extra numbers
have degree at most four?
Theorem~\ref{th:mixed105} gives such a field, even for a fixed
family of quartics whose members all pass the local tests.
A related construction works when all variables range over
the field, including elements with denominators.

Fix an effective algebraic closure of \(\Q\). A decidable field
here has decidable membership in this closure. Effective Northcott
means that for every rational \(B\ge1\) one can list all elements
of absolute multiplicative Weil height at most \(B\).
We use many-one completeness among computably enumerable sets.
Our source is the set of programs halting on input zero.
A smooth integral point at \(p\) has coordinates in \(\Z_p\)
and at least one partial derivative a unit.

Write \(\mathcal D_L=\{\xi\in L:\xi^2\in\Z\}\).
For a positive integer \(a\) take
\[
 H=X^2-aY^2-rCW^2+Z-Ca,\qquad H(H+a^3)=Z^3,
\]
where \(r=0,1\), omitting \(W\) for \(r=0\).

\begin{restated}{th:pair105}
There are a positive nonsquare integer \(C\), a decidable
totally real multiquadratic field \(L\) of infinite degree
with effective Northcott and a computable increasing sequence
of primes \(a_i\) with the following properties.
At \(a_i\), halting gives \(X,Y\in\mathcal D_L\) with
\(X^2-a_iY^2=Ca_i\), hence points of both equations with
all remaining coordinates zero. Nonhalting excludes even
\(L\)-points. The same reduction works over each
\(\mathcal O_L\subseteq R\subseteq L\). The parameter sets
are many-one complete over the two endpoints and with
\(X,Y\in\mathcal D_L\) and remaining variables in \(\Z\).
For every \(a\ge1\) both affine hypersurfaces are smooth,
geometrically integral and have a real point and smooth
integral points at every prime. Neither has an affine line
factor over \(\mathbb C\).
\end{restated}

For \(m\ge1\) we also consider the quartic
\[
 \begin{aligned}
 &\big(U^2-(a+1)n-aC\big)^2-4an(n+C)\\
 &\hspace{18mm}+\big((2aC)^4+1\big)(2n^2+1)
                       \sum_{j=1}^m Z_j(Z_j+1)=0 .
 \end{aligned}
\]
Write \(R_q(L)\) for the elements of \(L\) integral at
all places over a fixed prime \(q\), and \(\mathcal I_4(L)\)
for the algebraic integers in \(L\) of degree at most four.

\begin{restated}{th:mixed105}
For the same data and a fixed \(q>5\), at \(a_i\) halting
gives a point with \(U\in\mathcal I_4(L)\), \(n\in\Z_{\ge0}\)
and all \(Z_j=0\). Nonhalting excludes every point with
\(U\in L,\ n\in R_q(L)\) and all \(Z_j\in\mathcal O_L\).
The parameter sets are many-one complete with
\(U\in\mathcal I_4(L)\) and the others in \(\Z\), and
with all coordinates in \(\mathcal O_L\).
For every \(a\ge1\) this hypersurface is smooth and
geometrically integral, with a real point and smooth integral
points at every prime. For \(m=1,2\) it has no affine line
factor over \(\mathbb C\).
\end{restated}

The degree four in each statement counts the unknowns.
The coefficient \(a\) is an input. In the second theorem,
allowing \(n\) arbitrary denominators would introduce
the rational solution \(U=Z_j=0,\ n=-aC/(a-1)\) at
every \(a>1\).

\paragraph{Precedents.}
Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} proved the representation theorem
underlying the negative solution to Hilbert's tenth
problem over the integers with unrestricted arity.
The preprint of Sun and Xie~\cite{SX} gives bounds
of four nonnegative or five unrestricted integer variables.
Here we allow algebraic integers in an infinite extension
and impose local and geometric restrictions on the equations.
Poonen~\cite{Poonen03} used an elliptic curve and a
choice of inverted primes to obtain undecidability in
a large subring of \(\Q\). Mazur and Rubin~\cite{MR104}
studied changes of Selmer rank under quadratic twists
and applications to Hilbert's tenth problem.
The local mechanism in their Lemma~2.10 explains the
choice of primes at which the two-torsion cubic has no
root. We give the descent needed here directly.
The finite-height property of multiquadratic fields falls
under Bombieri and Zannier~\cite{BZ103}. We need an
effective cutoff on the layers, which we prove below.

Ganz~\cite[Theorem~5.2(3) and Proposition~5.13(2)]{Ganz103}
separates root tests and Diophantine problems over algebraic
fields, and gives a binary norm construction using a
transcendental element. The prime cluster theorem of Maynard~\cite[Theorem~3.5]{May73}
does not specify which pair of shifts will succeed. In an
earlier construction this left a fixed finite list of ternary
equations when we wanted integral solutions.
We now use Frei and Tinkov\'a~\cite[Corollary~1.6]{FT50}
before applying the cluster theorem. Their result lets us
control the prime divisors of every difference between shifts.
The ratio of a common multiple to the successful difference
then enters the two square roots. It never enters the
equation as a separate input. Neither theorem uses \(abc\).

\paragraph{A calculation.}
For \(C=37843200,\ a=1009\) take \(p_i=8689,\ p_j=7393\).
Their difference is \(1296\), so \(\alpha=C/1296=29200\).
The identity in Figure~\ref{fig:one105} gives
\(X^2-aY^2=1009\cdot29200\cdot1296=38183788800\).
The two numbers \(X,Y\) need not lie in the same quadratic
field. Their sum \(U\) has degree at most four, and
\(n=Y^2=215875600\) is an ordinary integer.

\begin{figure}[htbp]
\centering
\begin{tikzcd}[row sep=2em,column sep=5em]
 p_i-p_j=\Delta \arrow[r,"{\alpha=C/\Delta}"]&
 X^2=a\alpha p_i,\quad Y^2=\alpha p_j\arrow[d,"{U=X+Y,\ n=Y^2}"]\arrow[dl,swap,"{\rm subtract}"]\\
 X^2-aY^2=aC & (U^2-(a+1)n-aC)^2=4an(n+C)
\end{tikzcd}
\caption{Every pair leads to the same level \(aC\).
The right branch records only one algebraic coordinate.}
\label{fig:one105}
\end{figure}

The field varies neither with the program nor with its
running time. The finite subfield containing an affirmative
witness may depend on both. The proof gives no equivalence
over three or four ordinary integers.

\section{The field and the elliptic curve}\label{sec:elliptic104}
\subsection{A height bound for new elements}

The time at which an index enters a computably enumerable
set need not be bounded by a computable function of that
index. If a late entry forced the field to contain a
particular small square root, the proposed membership
algorithm could fail. The following bound allows us to decide
membership without knowing these entry times.

Write
\(K_{-1}=\Q\). At each stage \(n\ge0\) adjoin to \(K_{n-1}\)
the square roots of a finite list of positive integers
\(d_{n,1},\ldots,d_{n,k_n}\), obtaining \(K_n\). Empty lists
are allowed. Put \(L=\bigcup_n K_n\).

\begin{lemma}\label{lem:inertia103c}
Suppose the lists are computable by stage. At each nonempty stage
\(n\) suppose there is a finite set \(P_n\) of odd primes
\(p>2^n\) unramified in \(K_{n-1}\), such that
\[
 \big(v_p(d_{n,j})\bmod2\big)_{p\in P_n,\ 1\le j\le k_n}
              \quad\text{has rank }k_n\text{ over }\mathbb F_2 .
\]
Then \(L\) is a decidable subfield with effective Northcott,
and \(\mathcal O_L\) is decidable. For any
\(\alpha\in K_n\setminus K_{n-1}\) there is a \(p\in P_n\)
such that
\begin{equation}\label{eq:inertia103c}
                     p\le4\exp(4h(\alpha)),
\end{equation}
where \(h\) is the absolute logarithmic Weil height.
\end{lemma}

\begin{proof}
At an odd rational prime, adjoining square roots of units gives
at most an unramified extension of degree two. After that extension
it suffices to adjoin a square root of the uniformiser to obtain
all the remaining square roots. Thus at any prime in \(P_n\)
with a nonzero row, inertia in \(K_n/\Q\) has order two.
Its nonidentity element changes exactly the signs in that row.
It fixes \(K_{n-1}\). Since the rows span the whole sign space,
these elements generate \(\operatorname{Gal}(K_n/K_{n-1})\),
which has order \(2^{k_n}\). In particular some such element
\(\sigma\) moves \(\alpha\). The group over \(\Q\) is abelian,
so the same element belongs to inertia at every place over the
chosen \(p\).

Normalise the absolute values at \(v\mid p\) by \(|p|_v=p^{-1}\)
and use the usual local degree weights divided by \([K_n:\Q]\).
Since the ramification index is two,
\[
 |\alpha-\sigma\alpha|_v
 \le p^{-1/2}\max(1,|\alpha|_v)\max(1,|\sigma\alpha|_v).
\]
For a local integer this follows by reduction modulo the maximal
ideal. Otherwise apply that reduction to \(1/\alpha\) and use
\(|\sigma\alpha|_v=|\alpha|_v\).
At other finite places omit the factor \(p^{-1/2}\), and at
infinite places use 2 in its place. The product formula for the
nonzero difference gives
\[
              0\le\log2+2h(\alpha)-\tfrac12\log p .
\]
This proves \eqref{eq:inertia103c} even for nonintegral elements.

Given \(B\ge1\), choose \(n_0\) with \(2^{n_0}>4B^4\).
Every element of \(L\) of multiplicative height at most \(B\)
belongs to \(K_{n_0}\). This finite layer is computable.
For degrees \(d\le[K_{n_0}:\Q]\), the primitive integral
minimal polynomial of such an element has all coefficients
bounded by \(2^dB^d\), by expanding the product over its roots
and using the formula for the multiplicative height. Enumerate
these polynomials and test field membership and height at their
roots. The comparisons are effective since the multiplicative
height of an algebraic number is real algebraic. This gives
effective Northcott. For an arbitrary algebraic number take
a rational upper bound on its height in this algorithm.
Integrality is decided by its minimal polynomial.
\end{proof}

\subsection{A fixed elliptic curve}

Let \(\mathcal P\) be the primes \(p\equiv1\bmod24\) at
which two is not a cube. We will adjoin square roots of
positive integers supported on \(\mathcal P\).
The next argument is an explicit descent on the curve
\(27.\mathrm{a}4\) in the LMFDB~\cite{E104}.
It explains why this choice of primes works.

\begin{lemma}\label{lem:curve104}
Let \(M\) be any compositum of real quadratic fields
whose radicands are positive and supported on \(\mathcal P\).
Then the only affine \(M\)-points of
\[
                      \mathcal E:\quad y^2+y=x^3
\]
are \((0,0)\) and \((0,-1)\).
\end{lemma}

\begin{proof}
Write \(\alpha=\sqrt[3]{2}\) and \(K=\Q(\alpha)\).
For every positive squarefree \(d\) supported on
\(\mathcal P\), including \(d=1\), we first show that
\[
                      E_d:\quad V^2=U^3+16d^3
\]
has rank zero over \(\Q\). These are the quadratic
twists of \(E_1\), which is obtained from \(\mathcal E\)
by \(U=4x,\ V=4(2y+1)\).

For a rational affine point of \(E_d\) the element
\(b=U+2d\alpha\) has norm \(V^2\ne0\). We claim that
all its finite orders are even. There is just one prime
over two and one over three, by the Eisenstein polynomials
of \(\alpha\) and \(\alpha+1\) respectively. Both have
residue degree one. Each prime dividing \(d\) is inert,
since \(X^3-2\) remains irreducible there, and has
residue degree three. In all these cases use the norm.
At any other prime \(p\), a pole of \(U\) has even order
by the curve equation, and \(p\) is unramified.
If \(U\) is integral at \(p\), any prime over \(p\)
dividing \(b\) has \(\alpha=-U/(2d)\) in the residue
field. There is at most one such prime, of residue degree
one, because the discriminant of \(X^3-2\) is \(-108\).
The norm again suffices.

The Minkowski bound for \(K\) is at most
\((4/\pi)(6/27)\sqrt{108}<3\), and the unique ideal
of norm two is \((\alpha)\). Thus \(K\) has class number
one and \(b\) is a square times a unit of positive norm.
The unit rank is one. Modulo squares the positive-norm
units have at most two classes, since \(-1\) has negative
norm. The unit \(\alpha-1\) represents the nontrivial
class. Indeed its norm is one and at the prime above two
every unit square is one modulo \(\alpha^2\), whereas
\(\alpha-1\) is not.

To determine the local class of \(b\), use
\(d\equiv1\bmod8\) and choose \(\sqrt d\in\Q_2\).
Then \(x=U/(4d)\) and \(2y+1=V/(4d\sqrt d)\) give
a point of \(\mathcal E(\Q_2)\), and
\[
              b=d\alpha^4(1+\alpha^2 x).
\]
For \(x\) integral the last factor is one modulo
\(\alpha^2\). Otherwise \(v_2(x)=-2j<0\) by
\(y^2+y=x^3\). Removing the square factor
\(\alpha^2 2^{-2j}\) from \(1+\alpha^2x\) leaves
\[
                2^{2j}x+2^{2j}/\alpha^2\equiv1
                                         \pmod{\alpha^2}.
\]
This rules out the other unit class. Hence \(b\) is
a square in \(K\).

For completeness, let \(r_i\) be the three conjugates
of a square root of \(b\), choosing its sign so that
\(\prod_i r_i=-V\). Put
\(s=\sum r_i,\ w=\sum_{i<j}r_ir_j\), both rational.
Expansion gives
\[
           (U+z)^3+16d^3-(-V-sz)^2=z(z-w)^2 .
\]
The chord and tangent law therefore gives a rational half
of \((U,V)\) at \((U+w,-V-sw)\), including the case
\(w=0\). Every rational point is divisible by two.
Finite generation~\cite[Chapter VIII]{AEC} proves the
rank assertion.

At any finite multiquadratic layer, the rationalised
Mordell--Weil group of \(E_1\) decomposes into character
spaces for the elementary abelian Galois group. The
space for \(d\) comes from \(E_d(\Q)\) by the change
\((U,V)\mapsto(U/d,V/(d\sqrt d))\). Indeed the character
projection is a rational multiple of the signed sum of
conjugate points, and the sum transforms by that character.
All spaces thus vanish. There is no point of order two,
since the required cubic root has degree three. Each layer
embeds into \(\Q_2\). Good reduction of \(\mathcal E\)
at two injects its odd-order torsion into
\(\mathcal E(\mathbb F_2)\), of order three.
The two displayed points and the point at infinity
exhaust every layer.
\end{proof}

\subsection{Primes for the construction}

We use Maynard's theorem for linear forms in a Chebotarev
set~\cite[Theorem~3.5]{May73}. Put
\(K_*=\Q(\sqrt[3]{2},\zeta_{24})\), a Galois extension
unramified outside two and three. The cubic splitting field
has group \(S_3\). Its intersection with \(\Q(\zeta_{24})\)
is exactly \(\Q(\sqrt{-3})\), its maximal abelian subfield.
The two nonidentity elements fixing \(\Q(\zeta_{24})\)
in \(\operatorname{Gal}(K_*/\Q)\) form one conjugacy class.
It gives exactly \(\mathcal P\), since at a split cyclotomic
prime the cubic has a root precisely for trivial action on
its roots. In particular, we can choose a prime in
\(\mathcal P\) with any specified unit residues at finitely
many primes greater than three. We can also require it to
be one modulo any fixed positive integer coprime to those
primes. Indeed in a larger cyclotomic compositum the only
compatibility with the cubic splitting field is still at
\(\Q(\sqrt{-3})\). Apply Chebotarev~\cite{Cheb51}.

\section[One parameter for both arities]{A single parameter for ternary and quaternary quartics}
\label{sec:pair105}

The prime cluster theorem
selects a pair of shifts only after the input has been
accepted. Here we make every difference of shifts divide
a fixed integer \(C\). The pair will determine a point
on an equation already fixed by the input.

For \(r=0,1\) and a positive integer \(a\), put
\begin{equation}\label{eq:one105}
\begin{aligned}
 H&=X^2-aY^2-rCW^2+Z-Ca,\\
 F_{a,r}&=H(H+a^3)-Z^3 .
\end{aligned}
\end{equation}
Omit \(W\) when \(r=0\). Write
\[
 \mathcal D_L=\{\xi\in L:\ \xi^2\in\Z\}.
\]
Every element of this set is an algebraic integer of
degree at most two. Degree four refers to the unknowns
after the input has been given.

\begin{theorem}\label{th:pair105}
There exist a positive nonsquare integer \(C\), a fixed
decidable totally real multiquadratic field \(L\) of
infinite degree with effective Northcott, and a computable
increasing sequence of primes \(a_i\) with the following
properties.
\begin{enumerate}
\item For every positive integer \(a\) and both \(r\),
\(F_{a,r}=0\) is smooth and geometrically integral,
has a real point and has a smooth integral point at every
prime. Over \(\mathbb C\) it has no affine line factor.
\item For \(a=a_i\), if program \(i\) halts on input zero
there are \(X,Y\in\mathcal D_L\) with
\(X^2-aY^2=Ca\). Both quartics have the resulting
point at \(Z=0\), with \(W=0\) when present.
If the program does not halt, neither quartic has an
\(L\)-point.
\item Consequently the same many-one reduction works
for every ring \(\mathcal O_L\subseteq R\subseteq L\).
It also works with just \(X,Y\) in \(\mathcal D_L\)
and the other coordinates in \(\Z\). The parameter sets
are many-one complete at the two endpoints and for
these mixed domains.
\end{enumerate}
\end{theorem}

The degree bound in part (ii) is on each coordinate.
Together they can generate a degree-four field. The next
section allows just one coordinate to vary in the extension.

\subsection{Making all differences usable}

Retain \(\mathcal P\) and \(K_*\) from
Section~\ref{sec:elliptic104}. Recall that \(\mathcal P\)
consists of the primes one modulo 24 at which two is
not a cube. We say that an integer is supported
on \(\mathcal P\) up to squares if its squarefree part
is supported on \(\mathcal P\).
Fix the length \(k\) supplied by Maynard's
theorem~\cite[Theorem~3.5]{May73} for the same field,
the same conjugacy class and two primes.

\begin{lemma}\label{lem:differences105}
There are computable choices, given \(k\), of
\(0<h_1<\dots<h_k\), an integer \(C>0\) divisible by
30, and a prime \(d\in\mathcal P\) such that
\begin{enumerate}
\item all \(h_i\) are multiples of \(24\prod_{p\le k}p\),
\item every \(\Delta_{ij}=h_i-h_j\), \(i>j\), divides
\(C\), and \(\Delta_{ij}\) and \(C/\Delta_{ij}\) are
supported on \(\mathcal P\) up to squares,
\item \(d\) has odd order in \(C\) and even order in
every \(\Delta_{ij}\).
\end{enumerate}
\end{lemma}

\begin{proof}
Choose \(B\) divisible by \(120\prod_{p\le k}p\) and put
\[
 h_i=B^{2k+2}v_i-B^{2i},\qquad
 P_{ij}=1-B^{2(i-j)}+B^{2(k+1-j)}(v_i-v_j).
\]
Then \(\Delta_{ij}=B^{2j}P_{ij}\).
We claim that we can take all \(P_{ij}\) to be distinct
members of \(\mathcal P\) at once. Use Frei and
Tinkov\'a~\cite[Corollary~1.6]{FT50} in the cone
\(0<v_1<\dots<v_k\). The linear parts are positive
there. Each is a multiple of the difference of two
coordinate forms, and no pair is proportional since
we take only \(i>j\). At primes dividing \(B\) all
values are one. At any other prime \(p\) the values of
the \(h_i\) can be prescribed independently modulo \(p\).
Choose distinct values, possible since \(p>k\).
Thus there is no fixed prime divisor of the product.

The maximal abelian subfield of \(K_*\) is
\(\Q(\zeta_{24})\). Indeed the group is a subgroup of
the product of \(S_3\) and the cyclotomic group projecting
onto both, with kernel of order three over the cyclotomic
factor. Its commutator group is that kernel, by projection
onto \(S_3\). Our class fixes the cyclotomic factor and
all \(P_{ij}\) are one modulo 24. This verifies the
abelian compatibility in the corollary. One may impose
unit values at any extra primes of the modulus by the
preceding argument and the Chinese remainder theorem.
The corollary proves the claim, so search terminates.
Choose \(d\in\mathcal P\) larger than \(B\) and all
the selected primes, and put
\[
                     C=d B^{2k}\prod_{i>j}P_{ij}.
\]
The three assertions follow.
\end{proof}

For any finite set \(S\) of primes above
\(4^{k+2}(k+1)^2\) there are arbitrarily large \(n\) with
\begin{equation}\label{eq:choice105}
 \left(\frac{n+h_i}{l}\right)=-1
 \quad(i=1,\ldots,k,\ l\in S),\qquad
     n+h_i,n+h_j\in\mathcal P\quad\text{for some }i>j.
\end{equation}
For each \(l\) expand the product of
\((1-\chi(t+h_i))/2\) over distinct residue shifts,
where \(\chi\) is the quadratic character.
A nonempty subproduct of characters has sum of absolute
value at most \(k\sqrt l\) by the Weil bound for the
squarefree polynomial formed from the corresponding linear
factors~\cite[Theorem~5.41]{LN}. After subtracting at most
\(k\) for zeros, the number of good residues is at least \(2^{-k}l-k\sqrt l-k>0\).
With \(D=\prod_{l\in S}l\), choose such residues for
\(b\) modulo \(D\), also taking \(b\equiv1\bmod24\).
The \(k\) forms \(Dv+b+h_i\) are units at primes of
\(D\), forbid one class at primes at most \(k\) outside
\(D\), and forbid at most \(k\) classes elsewhere.
Their slope is coprime to the discriminant of \(K_*\).
Maynard's theorem applies with our fixed \(k\), though
its starting threshold can vary. Take \(n=Dv+b\).

\subsection{Two new square roots for an accepted input}

Fix a prime \(q>5\) not dividing \(C\). Require all
labels \(a_i\) to be one modulo \(q\).
At stage \(s\) assign \(a_s\), then act once on each
untreated \(i\le s\) seen to halt within \(s\) steps.
All labels and all primes selected as \(n+h_i,n+h_j\)
exceed \(C+1,q,4^{k+2}(k+1)^2\) and every earlier
prime of either kind. Only the selected pair of primes
is recorded per action.

Choose \(a_s\in\mathcal P\) so that
\begin{equation}\label{eq:label105}
\begin{split}
 (C/a_s)&=-1,\qquad(\Delta_{ij}/a_s)=1\quad(i>j),\\
 (a_u/a_s)&=1\quad(u<s),\\
 (p/a_s)&=-1\quad\text{for every prime selected in an earlier action}.
\end{split}
\end{equation}
Here \((\cdot/a_s)\) is the Legendre symbol.
Take the residue of \(a_s\) to be one at \(q\), the
earlier labels and the odd prime factors of \(C\)
other than \(d\). Prescribe nonsquare unit residues
at \(d\) and at the selected primes of earlier actions.
At two and three use \(a_s\equiv1\bmod24\).
The moduli requiring nonsquare residues are disjoint
from the others. Cyclotomic compatibility for
\(\mathcal P\) as in Section~\ref{sec:elliptic104}
and quadratic reciprocity give all the requirements.
In particular two distinct labels are squares modulo
one another.

When acting on input \(u\), set \(a=a_u\).
Use \eqref{eq:choice105} with all currently assigned
labels except \(a\) as \(S\). Choose a successful pair
\(p_i=n+h_i,\ p_j=n+h_j\), \(i>j\), with the size
conditions above and \(p_i,p_j>2^s\). Put
\begin{equation}\label{eq:rad105}
 \alpha=\frac C{\Delta_{ij}},\qquad
                X=\sqrt{a\alpha p_i},\qquad
                Y=\sqrt{\alpha p_j}.
\end{equation}
Adjoin just these two roots. The identity
\[
       X^2-aY^2=a\alpha(p_i-p_j)=aC
\]
is independent of which pair succeeded. This is the
reason we can choose one equation before knowing the pair.

At every other current label \(l\), the symbols of
\(\alpha,p_i,p_j\) are all \(-1\) and the symbol of
\(a\) is \(1\). Thus both radicands are unit squares
in \(\Q_l\). At a future label the same calculation
holds by \eqref{eq:label105}. Consequently any label
never acted on splits completely in every finite layer.

Let \(L\) be the union. Each selected prime occurs to odd
order in exactly its own radicand, with order zero in
all preceding radicands and the others at that stage.
These primes give the identity matrix in
Lemma~\ref{lem:inertia103c}, hence effective Northcott
and decidable membership in \(L\) and \(\mathcal O_L\).
There are infinitely many halting programs, giving
infinite degree. All squarefree parts are supported
on \(\mathcal P\), so Lemma~\ref{lem:curve104} applies.
This uses existence of one fixed finite \(k\), without
a numerical optimisation or a bound on running times.

\begin{example}\label{ex:pair105}
For a small illustration of the identity take shifts
\(0,1296,3600\). Their differences are \(36^2,60^2,48^2\),
all dividing \(C=73\cdot720^2=37843200\).
Use the labels \(769,1009,1153\), all in \(\mathcal P\)
and pairwise quadratic residues. The symbol of \(C\)
at each is \(-1\). For \(a=1009\), \(n=7393\) gives
three primes \(7393,8689,10993\) in \(\mathcal P\).
For the first two, \(\alpha=29200\) and
\[
                 256002269200-1009\cdot215875600
                  =38183788800=1009C .
\]
At the other labels all three primes are nonsquares.
For \(a=769\) one may take \(n=16633\).
The script \path{verification105/pair105.py} checks all
six pair choices and the protection of the remaining
label \(1153\). This illustrates the arithmetic independently
of the size requirements in the infinite construction.
\end{example}

\subsection{The elliptic projection}

\begin{proof}[Proof of Theorem~\ref{th:pair105}]
The map to the affine elliptic curve of
Lemma~\ref{lem:curve104} is
\[
                      (x,y)=(Z/a^2,H/a^3).
\]
Every point over \(L\) therefore has \(Z=0\) and
\(H=0\) or \(-a^3\). For a label \(a\) never acted on,
embed any layer containing a proposed point into
\(\Q_a\). We would have
\[
       X^2-rCW^2=a(Y^2+u),\qquad
                         u=C\quad\text{or}\quad C-a^2 .
\]
Both residues of \(-u\) are nonsquares modulo \(a\),
since \(-1\) is a square. For integral \(Y\) the
parenthesis is a unit. At a pole it has order \(2v_a(Y)\).
The right hand side always has odd order. On the left
a nonzero square, or a nonzero value of the unramified
quadratic norm for \(r=1\), has even order.
Thus neither branch has a global point. Formula
\eqref{eq:rad105} supplies the positive cases.

Now let \(a\) be any positive integer. A real point has
\(X=\sqrt{Ca}\) and other coordinates zero. At \(p\mid a\)
take \(Z=1\) and all other coordinates zero modulo \(p\).
Then \(H=1\) and \(F_Z=-1\) modulo \(p\). At \(p\nmid a\)
take \(Z=W=0\) and solve \(X^2-aY^2=Ca\bmod p\).
At odd primes this uses the split form or the finite
field norm for units and the origin for zero. At two
take the origin since \(C\) is even. Here \(F_Z=a^3\)
modulo \(p\). All these points lift.

Over \(\mathbb C\) use invertible coordinates with
\(UV=X^2-aY^2\). Over the affine elliptic curve the
equation becomes
\[
                     UV=f+rCW^2,\qquad f=Ca+a^3y-a^2x.
\]
The nonzero right hand side gives an integral ring by
embedding the quotient into the Laurent polynomial
ring in \(U\) over the affine curve ring with \(W\)
adjoined when present. Indeed reduction of mixed monomials
leaves only powers of \(U\) or positive powers of \(V\).
Their images have distinct exponents and nonzero leading
coefficients over a domain. The zeros of \(f\) correspond
to the roots of
\[
              (Z-Ca)(Z-Ca+a^3)-Z^3=0.
\]
A rational root would give a rational point on the
elliptic curve. Thus \(Z=0\), forcing \(C=0\) or
\(C=a^2\), both impossible. The cubic is irreducible
over \(\Q\), hence separable. Its three simple roots
give three simple zeros, as the quotient by \(f\) is
the cubic algebra itself. The displayed surface or
threefold is therefore smooth, including at \(U=V=0\)
and \(W=0\) when present.

In arity three a morphism from the affine line has constant
projection to the elliptic curve, by extension to the
projective line and Riemann--Hurwitz. The general fibre is
a multiplicative group, which contains no nonconstant
image of an affine line. In arity four the divisor \(U=0\)
is a line times the cover \(CW^2=-f\), branched at the
three simple zeros and the pole of order three at infinity.
Its completion in the curve factor has genus three.
The complement is the affine elliptic curve times
\(\mathbb C^\times\times\mathbb C\), so it has
second Betti number two, and the smooth divisor has
first Betti number at least six. The Gysin sequence
gives nonzero third cohomology, excluding a product with
the affine line by the dimension theorem for smooth
affine surfaces~\cite[Theorem~7.2]{Milnor103}. Finally membership in \(\mathcal D_L\)
is decidable. Enumeration at the stated endpoints and
on the mixed domains proves completeness.
\end{proof}

\section[One coordinate in the extension]{One algebraic coordinate and ordinary integers}
\label{sec:mixed105}

A sum \(U=X+Y\) and the ordinary integer \(n=Y^2\)
usually suffice to recover the point of \eqref{eq:rad105}.
Squaring the relation introduces an exceptional value at
\(U=0\). This is where we use the fixed prime \(q\) in
the construction. For a number field or an algebraic
extension \(L\) write \(R_q(L)\) for the subring of
elements integral at all places above \(q\).

For \(m\ge1\), take unknowns \(U,n,Z_1,\ldots,Z_m\)
and a positive integer parameter \(a\). Set
\begin{equation}\label{eq:mixed105}
\begin{aligned}
 B&=(a+1)n+aC,\qquad D=(a-1)n+aC,\\
 G&=(U^2-B)^2-4an(n+C)=(U^2-D)^2-4nU^2,\\
 M&=(2aC)^4+1,\qquad g=2n^2+1,\\
 P_{a,m}&=G+Mg\sum_{j=1}^m Z_j(Z_j+1).
\end{aligned}
\end{equation}
Let \(\mathcal I_4(L)\) denote the algebraic integers
in \(L\) of degree at most four over \(\Q\).

\begin{theorem}\label{th:mixed105}
Use the same \(C,L,a_i,q\) as above.
For every positive integer \(a\), \(P_{a,m}=0\) is
a smooth geometrically integral affine quartic with
a real point and smooth integral points at all primes.
For \(m=1,2\) it has no affine line factor over
\(\mathbb C\).
For the parameters \(a_i\) the following are equivalent.
\begin{enumerate}
\item Program \(i\) halts on zero.
\item There is a point with \(U\in\mathcal I_4(L)\),
\(n\in\Z_{\ge0}\) and all \(Z_j=0\).
\item There is a point with \(U\in L,\ n\in R_q(L)\)
and all \(Z_j\in\mathcal O_L\).
\end{enumerate}
In particular the same many-one reduction applies with
one coordinate in \(\mathcal I_4(L)\) and all others
in \(\Z\), and also with all coordinates in
\(\mathcal O_L\). The parameter sets for those domains
are many-one complete.
\end{theorem}

\begin{proof}[Arithmetic of the reduction]
Take \(U=X+Y\), \(n=Y^2\) from \eqref{eq:rad105}.
Then \(D=X^2-Y^2\) and \(U^2-D=2UY\).
This proves (i) implies (ii), and (ii) implies (iii).

For the converse take a finite layer \(K\) containing
the coordinates. At every embedding into the reals,
\[
 \sum_j Z_j(Z_j+1)
 \le\frac{4an(n+C)}{M(2n^2+1)}
 \le \frac{2a(1+C)}{M}<\frac12.
\]
The second inequality uses \(2n\le 2n^2+1\).
If \(z\in\mathcal O_K\setminus\{0,-1\}\), both \(z\)
and \(z+1\) have nonzero integer norm. The arithmetic
mean of the conjugates of each of \(z^2,(z+1)^2\)
is therefore at least one. The identity
\(2z(z+1)=z^2+(z+1)^2-1\) gives
\(\operatorname{Tr}_{K/\Q}(z(z+1))\ge[K:\Q]/2\).
All the other terms have nonnegative trace. Averaging
the strict bound shows that every \(Z_j\) is zero or
minus one. Hence \(G=0\).

For \(a=a_i\) we have \(a\equiv1\bmod q\) and
\(q\nmid C\). If \(U=0\), then \(D=0\) and
\[
                           n=-\frac{aC}{a-1},
\]
which fails integrality at \(q\). We may thus set
\[
          Y=(U^2-D)/(2U),\qquad X=U-Y .
\]
The equation gives \(Y^2=n\) and \(X^2-aY^2=aC\).
By Theorem~\ref{th:pair105} this is impossible at a
nonhalting input. The remaining completeness statements
follow by enumeration.
\end{proof}

\begin{example}\label{ex:mixed105}
In Example~\ref{ex:pair105} take \(a=1009\),
\(n=215875600\) and
\[
            U=\sqrt{256002269200}+\sqrt{215875600}.
\]
Then \(G=0\). The alternative at \(U=0\) would require
\(n=-265165200/7\). Here \(q=7\) works for \(1009\)
and a separate protected label \(15121\).
The script \path{verification105/mixed105.py}
checks these data, the discriminants below and local
lifts. Over the entire field the exceptional value
is permitted and gives an immediate point with \(U=0\).
This explains the restriction on \(n\).
\end{example}

\begin{proof}[Geometry and local points in Theorem~\ref{th:mixed105}]
Take \(U=\sqrt{aC}\), \(n=0\) and all \(Z_j=0\)
for a real point. At \(p\mid 2aC\), the origin modulo
\(p\) works with \(Z_1\)-derivative one, since \(C\)
is even. At all other primes \(p\ge7\), choose a point
on \(X^2-aY^2=aC\) modulo \(p\) with \(XY(X+Y)\ne0\).
There are \(p-(a/p)\) points and each of the three
lines removes at most two. In the borderline split
case \(p=7\) at most one coordinate axis meets the
conic since \(-a\) is a nonsquare. Take \(n=Y^2\),
\(U=X+Y\) and all \(Z_j=0\). Now \(P_U=8UXY\ne0\).
This proves the local assertion.

Over \(\mathbb C\), treat the equation as quadratic
in \(Z_1\). Its coefficients are relatively prime since
\(G\) is monic in \(U\) and \(g\) has no factor in
common with \(G\). After making the equation monic,
its discriminant has a simple pole at either zero of
\(g\), hence is a nonsquare. This proves geometric
integrality. If \(g=0\), then \(G=G_U=0\) would force
\(D=0\) or \(n(n+C)=0\), both impossible at a nonreal
\(n\). At a singular point with \(g\ne0\), all
\(Z_j=-1/2\). Write \(b=mM/4\). The two possibilities
\(U=0\) and \(U^2=B\) from \(G_U=0\) would give a
multiple zero in \(n\) of, respectively,
\[
                D^2-bg,\qquad -4an(n+C)-bg.
\]
Their discriminants are
\[
  4b((a-1)^2+2a^2C^2-2b),\qquad
              16a^2C^2-4b(4a+2b).
\]
Both are strictly negative since \(b\ge4a^4 C^4\)
and \(C\ge30\). The derivative test also proves that
the plane curve \(T=\{G=bg\}\) is smooth.

We finish with the assertion about affine line factors.
Write \(V\) for the complex hypersurface and
\(B_0=\mathbb A^2_{U,n}\setminus\{g=0\}\).
The two lines \(g=0\) meet \(T\) transversely in eight
points in total, since the monic quartic in \(U\) has
no repeated root there. Write \(T^\circ=T\cap B_0\).
There are at most four components of \(T\) since
projection to \(n\) is finite of degree four.

For \(m=1\) use Euler characteristic with compact supports.
Over \(B_0\) there is a double cover branched along
\(T^\circ\), and over the eight deleted points the fibres
are lines. Thus
\[
  \chi_c(V)=2\chi_c(B_0)-\chi_c(T^\circ)+8
           =14-\chi_c(T)\ge10.
\]
Indeed \(\chi_c(B_0)=-1\), and a smooth connected
affine curve has Euler characteristic at most one.
A product with a line would have a smooth connected
affine curve as its other factor, which is impossible.

For \(m=2\) a linear change after translation over
\(\mathbb C\) gives \(uv=(bg-G)/(Mg)\) above \(B_0\).
Denote this open part of \(V\) by \(V^\circ\).
Its smooth divisor \(u=0\) is
\(T^\circ\times\mathbb A^1\), and the complement is
\(B_0\times\mathbb C^\times\), of second Betti number
two. Removing eight points from the smooth affine curve
\(T\) increases its first Betti number by eight, by the
formula for a punctured compact Riemann surface on each
component. The Gysin sequence of the divisor therefore
gives \(H^3(V^\circ,\Q)\ne0\).
The deleted set \(V\setminus V^\circ\) is a disjoint
union of eight affine planes, a smooth divisor with
zero second cohomology. A second Gysin sequence gives
a surjection \(H^3(V,\Q)\to H^3(V^\circ,\Q)\).
This excludes an
affine line factor by the dimension theorem for smooth
affine surfaces~\cite[Theorem~7.2]{Milnor103}.
\end{proof}

The trace argument uses no bound on the degree of the
layer containing a proposed point. In contrast, the
positive construction needs only the two quadratic roots
in \eqref{eq:rad105}. Their sum need not be rational.
Restricting \(U\) to ordinary integers therefore loses
the forward implication of the construction.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}